\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor,tikz}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\tww}{\operatorname{tww}}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\bin}{h_2}
\newcommand{\col}{\mathcal A}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{Twin-width at most four versus any fixed bound}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={Twin-width at most four versus any fixed bound}}
\begin{document}
\maketitle
\begin{abstract}
We prove that for every fixed integer $w\ge 4$, distinguishing twin-width at most four from twin-width greater than $w$ is NP-hard even on connected bipartite graphs of maximum degree at most three and arbitrarily large fixed girth.
In particular, unless $\mathrm P=\mathrm{NP}$, no deterministic FPT approximation for twin-width can bound the output width by a computable function of the input threshold.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6 Pro generated the original proof of Theorem~\ref{thm:main}.
Codex (GPT-6) simplified the proof and wrote this manuscript.

\section{Introduction}

A contraction sequence of a nonempty graph $G$ starts with the singleton partition of $V(G)$ and repeatedly merges two parts until one part remains.
We seek a sequence in which every part has mixed adjacency to few other parts.
Bonnet~\cite{open} asked whether, for some computable functions $f,\psi\colon\mathbb N\to\mathbb N$, one can solve the following problem in time $f(k)|V(G)|^{O(1)}$.

\boxproblem{Approximation of twin-width}
{A nonempty finite simple undirected graph $G$ and a nonnegative integer $k$.}
{Give a sequence of width at most $\psi(k)$ or correctly report $\tww(G)>k$.}

\begin{definition}[{\cite[p.~7]{tww1}, \cite[Section~3.1.1]{strict}}]
Two distinct parts are \emph{neighbors} if some edge joins them.
They are \emph{red neighbors} if, in addition, some pair of vertices across the parts is nonadjacent.
The \emph{width} of a contraction sequence is the maximum number of red neighbors of any part in any of its partitions.
Its \emph{support width} counts all neighbors instead.
Minimizing these quantities over all sequences gives the \emph{twin-width} $\tww(G)$ and the \emph{strict twin-width}, respectively.
\end{definition}

\begin{restatable}{theorem}{mainresult}\label{thm:main}
For any fixed integers $w\ge 4$ and $g\ge 3$, there is a deterministic polynomial-time reduction from \textup{\textsc{3-Sat}} to a connected bipartite graph $G$ of maximum degree at most three and girth at least $g$.
If the formula is satisfiable, $G$ has a contraction sequence of support width at most four, constructible in polynomial time given a satisfying assignment.
If the formula is unsatisfiable, $\tww(G)>w$.
\end{restatable}

Thus a polynomial-time algorithm for the case $k=4$ would solve \textsc{3-Sat} in polynomial time.
Take $w=\max\{4,\psi(4)\}$ and accept precisely when the output is a valid sequence of width at most $w$.
Conversely, if $\mathrm P=\mathrm{NP}$, we can test in polynomial time whether a prescribed prefix extends to a sequence of width at most $k$.
The remaining merges form a polynomially verifiable certificate.
Starting with the empty prefix, we can therefore reject or construct a sequence of width at most $k$ by testing all possible next merges.

\paragraph{Previous bounds.}
Graphs of twin-width at most one can be recognized in linear time, with a witnessing sequence in the positive case~\cite{one}.
Berg\'e, Bonnet, and D\'epr\'es~\cite[Theorem~1]{bbd} proved that deciding whether $\tww(G)\le 4$ is NP-complete.
A recent preprint~\cite[Theorem~1]{path} gives, for every constant $c\ge 1$, a gap between $k$ and $ck$ for some $k$ depending on $c$, even with a path decomposition of bounded width.
Another preprint~\cite[Theorem~A]{exp} gives a gap between optimum exactly $k$ and optimum $\Omega(2^k)$ for all sufficiently large fixed $k$, with a sequence of width $O(k2^k)$ supplied.
In \cref{thm:main} the smaller bound stays at four as the larger bound grows.
Our reduction supplies the graph alone.

The choice of running-time parameter matters.
For a graph of twin-width $t$, Balab\'an, Ganian, and Rocton~\cite{bgr} obtained a sequence of width at most $t+1$ in FPT time parameterized by the minimum number of edges whose deletion leaves a forest.
Ganian and Rocton~\cite[Theorem~20]{gr} obtained a sequence of width at most $q(t)$ for a computable function $q$ in FPT time parameterized by treedepth.

Subdividing every edge of a subcubic graph a fixed number of times can enforce any fixed girth bound while leaving the twin-width of the class unbounded~\cite[Section~1]{small}.
For subdivisions of girth at least five with at least two new vertices on each edge, Ahn, Chakraborti, Hendrey, and Oum~\cite{subdiv} characterized twin-width at most three by a finite list of forbidden minors of the original multigraph.
Our reduction uses long paths to enforce the girth bound and a contraction sequence of width at most four in the satisfiable case.

\paragraph{Proof idea.}
We reduce from coloring a graph with a fixed number of colors.
For each small vertex set we take one binary string per proper coloring of that set.
A global coloring selects one string per set.
In the corresponding contraction sequence we first forget the other strings, retaining the selected ones until a common stage.

To recover a coloring from \emph{any} narrow sequence, we look at a single partition.
We name each part and measure how much information each string reveals about the part containing a vertex.
We enforce two properties.
Only a bounded number of strings at each set reveal much information, and each such string has a descendant revealing much information when we add one or two vertices.
If a string has two such descendants, we can increase the number of choices.
Eventually extensions are unique, and we recover a proper coloring.

The difficulty is to control the information in one string by that in another.
We state the needed implication in \cref{lem:direction} and prove it in \cref{sec:direction}.
Extending a coloring also requires duplicating its string for every extension.
When there are at least two copies, each reveals no information once the others are known.
In \cref{sec:extend} we add a little noise to each copy and use continuity to prove that extending by two vertices gives the same choice as extending twice by one vertex.

\section{Graphs built from matchings}\label{sec:matching}

Fix $w$ and $g$ as in \cref{thm:main}.
All logarithms are binary.
We describe the graph by an auxiliary multigraph of maximum degree three.
We call its vertices \emph{sites} and its edges \emph{links}.
Each site carries a set of points, usually all assignments to several binary strings.
We distinguish the two ends of a link, counting each end at a site as one incidence there.
Each link specifies a nonempty partial matching between the two point sets.
A loop uses two distinct incidences at the same site, with a separate copy of the point set on each side of the matching.

For each point at a site create a vertex.
For each incidence at the site attach a private path of length $g$ to each of these vertices.
For every matched pair add a new vertex adjacent to the two corresponding path ends.
Thus traversing a link between matched points takes $2g+2$ edges.
The graph is simple and subcubic.
All site vertices can be on the same side of a bipartition, since the paths have equal length and the two ends of a matched pair have a common neighbor.
Every cycle contains an entire path of length $g$, as deleting the paths leaves only isolated vertices and disjoint paths of length two.

\paragraph{An arbitrary partition.}
Call the name of the part containing a point's vertex its \emph{color}.
This use of colors is separate from the input graph coloring.
In a partition of red degree at most $w$, each part has at most $w+3$ neighbors.
Indeed, a fixed vertex in the part has a neighbor in each completely adjacent part.
Let $A=(2g+2)\lceil\log(w+4)\rceil$.
Given a starting color, the endpoints of all walks of at most $l$ links have at most $2^{Al}$ possible colors.
At an edge of the graph we either stay in the same part or move to one of its neighbors.
This bound includes all choices of the walk and also holds in reverse.
We will refer to $Al$ as the cost of the walk.
Parts may meet any number of sites.

\paragraph{Constructing a sequence.}
Conversely, at specified stages we partition the points of each site by their values on a set of visible bits.
Initially all bits are visible.
In one step each site may forget one visible bit or keep its partition.
At a link, draw the bipartite graph on the current classes on its two sides, joining classes containing a matched pair.
Call a step \emph{legal} if after the step every component of every such bipartite graph has at most two classes on each side.

\begin{lemma}\label{lem:binary}
A sequence of legal steps forgetting all bits gives binary merges of support width at most four, ending with one part per site and the support adjacencies of the auxiliary multigraph, ignoring loops and multiplicities.
\end{lemma}
\begin{proof}
At a site and at each distance along each of its incident paths, keep a separate copy of the point partition.
Group the middle vertices of each link by the components of the bipartite graph.
Initially these groups are singletons.
As the point partitions coarsen, components can only merge.

For one step leave the middle vertices in their old groups.
At each site update the path copies from their ends toward the site, then update the site itself.
Within each copy, forgetting one bit pairs disjoint old classes, so perform these merges one at a time.
An old class sees at most one class in each adjacent copy along the paths.
An updated class sees at most two classes toward the site and one in each already updated copy farther out.
At the site it sees at most three.
At a path end, a new class sees at most two old middle groups, one per old class, and at most two classes toward the site.
Each middle group still sees at most two classes on each side.

Now merge middle groups within each new component in any binary order.
Each intermediate group lies in one new component and hence has at most four neighbors.
Path ends only lose neighbors.
After the last step shorten the paths and absorb the middle vertices into an endpoint.
Absorbing a degree-one or degree-two vertex into a neighbor cannot increase the latter's degree in the support graph.
\end{proof}

We use two simple criteria for legality.
If the visible data on both sides agree up to a bijection except for at most one bit on each side, a component fixes the common data and has at most two classes per side.
For a partial matching it suffices to check the data on the matched points.
In particular, on an identity link one visible position exclusive to each side is allowed.
Adding a fixed bit mask modulo two, denoted by $\oplus$, permutes the classes whenever the visible positions agree.

\subsection{Information carried by a string}

For finite random variables we write $H(F\mid Z)$ for conditional entropy and
$I(F;G\mid Z)=H(F\mid Z)-H(F\mid G,Z)$ for conditional mutual information.
We use the entropy chain rule, which follows by factoring the joint mass function.
Mutual information is the average relative entropy of the joint law from the product of its marginals.
Relative entropy $D(P\Vert Q)=\sum_x P(x)\log(P(x)/Q(x))$ is nonnegative by $\ln u\le u-1$, with the usual limiting conventions.
In particular, conditioning decreases entropy on average.
A list of at most $2^a$ possibilities gives conditional entropy at most $a$, by comparison with the uniform distribution.

For variables $X_1,\ldots,X_l$ independent given $Z$, let $X$ denote their tuple and $X_{-i}$ the tuple omitting $X_i$.
We will use
\begin{equation}\label{eq:ind}
 I(F;X\mid Z)\le\sum_{i=1}^l I(F;X_i\mid X_{-i},Z).
\end{equation}
Expand the left side in order.
Conditioning also on later variables leaves the entropy of $X_i$ unchanged before seeing $F$ and can only decrease it after seeing $F$.
When $F$ is determined by $X,Z$, the left side is $H(F\mid Z)$ and each summand is $H(F\mid X_{-i},Z)$.

An attachment at a site starts with a link to a new copy of its points.
To accommodate several attachments, use a binary tree of identity links and give each attachment a separate leaf.
All sites in the attachment carry the original point set.
We use identity links on trees and attach cycles of matchings at leaves, allowing loops.
Such an attachment can be removed after \cref{lem:binary} by shortening each cycle into its attachment vertex and pruning the tree from the leaves up.

For a block of $B$ bits we provide all fixed masks by a binary tree.
Address a mask of weight $j$ by encoding $j$ in $\lceil\log(B+1)\rceil$ bits, followed by its rank among the masks of weight $j$ in $\lceil\log\binom Bj\rceil$ bits.
These addresses are prefix-free.
A loop at the leaf applies the mask.
For a bounded number of attachments at the original site, a trip to that leaf and back costs
\begin{equation}\label{eq:mask}
 2A\log\binom Bj+O(\log(B+1)).
\end{equation}
In particular we can toggle a single bit with logarithmic cost.

We need the following attachment for a pair of strings.
All lengths in the lemma are fixed positive rational multiples of a scale parameter $m$, except that the remaining data may consist of any $O(m)$ bits.
We use sufficiently large multiples of a fixed integer for $m$.
The bounds on the length ratios and on column sizes below are fixed before choosing this integer.

\begin{lemma}\label{lem:direction}
Let a site have points $(U,X,Z)$ with $U$ and $X$ binary strings and $Z$ the remaining bits.
Suppose each single-bit flip is possible by a walk of $O(\log m)$ links from the site back to itself.
For fixed rational $0<\rho\le 1/2$ and $0<\varepsilon<1$, an attachment constructible deterministically in time $2^{O(m)}$ has the following properties.
\begin{enumerate}
\item Forgetting the bits of $X$ in order before forgetting any bit of $U$ is legal throughout the attachment.
Bits of $Z$ may be forgotten at any time.
All copies follow the site's order.
\item At any partition of red degree at most $w$, let $J$ be the color at the site.
Let $U$ be uniform and independent of $(X,Z)$.
Suppose $(X,Z)$ consists of independent groups of boundedly many bits, called columns.
Given $Z$, the bits of $X$ are independent and both values of each bit have probability at least $\rho$.
Then
\begin{equation}\label{eq:direction}
 H(J\mid X,Z)\le |U|/8 \quad\Longrightarrow\quad
 H(J\mid U,Z)<\varepsilon |X|.
\end{equation}
\end{enumerate}
The same attachment works for all such distributions.
\end{lemma}

We write $U\to X$ for the attachment enforcing \eqref{eq:direction}.
Thus in a sequence obtained by forgetting bits we can erase $X$ first.
Conversely, in any narrow sequence, by the time $U$ reveals little of the color, the information from $X$ is below the prescribed threshold.

\section{Extending local colorings}\label{sec:extend}

Let $b=128A$, $r=2b$, and $p=r^r$.
Consider a graph $F$ to be colored with colors in $[r]=\{1,\ldots,r\}$.
For each $S\subseteq V(F)$ with $|S|\le r$, let $\col_S$ be the set of proper $r$-colorings of $F[S]$.
We call these colorings the \emph{labels} of $S$.
There are at most $p$ of them.
For $S\subseteq T$, restriction from $\col_T$ to $\col_S$ is onto.
Indeed, we can use a fresh color for each added vertex.
For an array $x$ of strings indexed by $\col_S$ define its copy at $T$ by
$(\Delta_{TS}x)_e=x_{e|_S}$ for $e\in\col_T$.

Each set $S$ will have a site with one $m$-bit string $X_a$ for each $a\in\col_S$, a common string $Y$, and local data $Z_S$.
Write $X$ for the array of strings at the site and $J_S(X,Y,Z_S)$ for its color.
Take $Y$ and all local data uniform and independent of one another and of $X$.
Sample $X$ by drawing the column of bits at each position independently from the same law $\mu$ on $\{0,1\}^{\col_S}$.
For each label $a$ let $E_a(S,\mu)=H(J_S\mid X_{-a},Y,Z_S)$.
We omit the arguments of $J_S$ when they are clear.

\begin{lemma}\label{lem:extend}
There are positive rational constants $\tau\le 1/128$ and $\rho\le 1/2$ depending only on $A$ such that the following conditions imply that $F$ is $r$-colorable.
\begin{enumerate}
\item At $\emptyset$, the only label has $E_a\ge m/8$ for the uniform bit law.
\item For every $S$ and every $\mu$ giving each column pattern probability at least $\rho$, at most $b$ labels satisfy $E_a(S,\mu)\ge\tau m$.
\item Whenever $S\subsetneq T$ adds at most two vertices, fix any $y,z_S,z_T$ and mask $R$ on the $B=|\col_T|m$ bits at $T$.
As $x$ varies, each value of $J_T(\Delta_{TS}x\oplus R,y,z_T)$ leaves at most
$2^{\tau m+2A\log\binom B{|R|}}$ possibilities for $J_S(x,y,z_S)$, where $|R|$ denotes Hamming weight.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show how to use \eqref{eq:ind} for dependent bits in a column.
Let $W$ consist of independent columns on a common set of labels, with every column pattern of probability at least $u>0$.
Let $J$ be a function of $W$.
Grouping the bits of each label into a string gives
\begin{equation}\label{eq:dependent}
 H(J)\le u^{-1}\sum_e H(J\mid W_{-e}).
\end{equation}
For a single column $C$ of $s$ bits and a fixed conditional law of $J$ given $C$, the quantity $I(J;C\mid T)$ is concave in the law of $C$ for any function $T$ of $C$.
Indeed, if $D$ selects a component of a mixture, adding $D$ to $C$ leaves the information unchanged, and expansion gives $I(J;D\mid T)+I(J;C\mid D,T)$.
Thus if one input law is pointwise at most $a$ times another, the same inequality holds for the corresponding informations, by expressing the second law as a mixture.

Compare $I(J;C)$ to the information for a uniform column at cost a factor $2^s$.
Apply \eqref{eq:ind} there and compare each term back at cost at most $1/(2^s u)$, taking $T=C_{-e}$.
For many columns, expand $I(J;W)$ in column order and use this bound given the past.
In each term for label $e$ also condition on all future bits of other labels.
This can only increase the term by independence of columns, as in \eqref{eq:ind}.
For fixed $e$ the resulting terms sum to $I(J;W_e\mid W_{-e})$.
This proves \eqref{eq:dependent}, also conditionally when the hypotheses hold in every fiber.

\paragraph{Adding noise.}
For an extension $S\subsetneq T$ by at most two vertices, let $W=\Delta_{TS}X\oplus R$, where the mask $R$ is independent of all site data and has independent identically distributed columns.
Suppose every mask pattern in one column has probability at least $u$, and each bit is one with probability at most $\lambda\le 1/2$.
Write $\nu$ for the column law of $W$ and let $\bin(x)=-x\log x-(1-x)\log(1-x)$ denote binary entropy.
For $a\in\col_S$ let $D_a=\{e\in\col_T:e|_S=a\}$.
Then
\begin{equation}\label{eq:lift}
 E_a(S,\mu)-(\tau+2Ap\bin(\lambda))m
 \le u^{-1}\sum_{e\in D_a}E_e(T,\nu).
\end{equation}
Indeed, condition on $X_{-a},Y,Z_S,Z_T,R$.
The conditional entropy of $J_S$ is $E_a(S,\mu)$.
By the third hypothesis, seeing $J_T(W,Y,Z_T)$ leaves entropy at most $\tau m+2A\E\log\binom B{|R|}$.
The binomial expansion gives $\log\binom Bj\le B\bin(j/B)$, so concavity bounds the expectation by $pm\bin(\lambda)$.
Thus the left side of \eqref{eq:lift} is at most the conditional entropy of $J_T$.
Keeping only $W_{-D_a},Y,Z_T$ in the conditioning can only increase this entropy.
Each column of $W$ has minimum mass at least $u$, and the same lower bound holds for each pattern on $D_a$ after fixing the other entries of the column.
Apply \eqref{eq:dependent} to the remaining strings to obtain \eqref{eq:lift}.

\paragraph{Choosing extensions.}
Let $\beta_0=1/8$.
For $j=0,\ldots,2b-1$, choose nonincreasing positive dyadic numbers $\theta_j\le 1/8$ so that $2Ap\bin(2\theta_j)\le\beta_j/4$ and let
$\beta_{j+1}=\beta_j\theta_j^p/(2p)$.
These choices are effective since $\bin(2^{-l})\le(l+2)2^{-l}$ for $l\ge 1$.
Take $\tau=\beta_{2b}/4$ and $\rho=\theta_{2b-1}^p$.

At each even $j$ starting at zero, maintain a set $S$ of size at most $j$ and a column law of minimum mass at least $\rho$.
Let $P$ be the labels with $E_a\ge\beta_jm$.
Initially use the empty set with the uniform law, so $|P|\ge1$.
Consider every extension $T$ by one or two vertices and every mask law as above with
$\lambda=2\theta_j$ and $u=\theta_{j+1}^p$.
By \eqref{eq:lift}, each $a\in P$ has an extension with $E_e\ge\beta_{j+2}m$, since the left side is at least $\beta_jm/2$ and $|D_a|\le p$.
For independent flips of probability $\theta_j$, we may take $u=\theta_j^p$, so some extension has $E_e\ge\beta_{j+1}m$.

If any of the laws considered gives more than $|P|$ labels at threshold $\beta_{j+2}m$, continue there with $j$ increased by two.
The count strictly increases, and by the second hypothesis it is at most $b$.
Thus we stop for some $j\le2b-2$.
All required sets then have size at most $r$.

At this stage each $a\in P$ has exactly one extension at threshold $\beta_{j+2}m$ for each $T$ and each allowed mask law.
For fixed $T$, the allowed one-column laws form a convex set.
Each possible extension reaches the threshold on a closed subset, by continuity of entropy.
These finitely many disjoint closed sets cover a connected set, so the selected extension is constant.

In particular, to add two vertices we can first add one with independent flips of probability $\theta_j$ and then the other with independent flips of probability $\theta_{j+1}$.
The combined mask copies the first flips and adds the second modulo two.
Its marginals are at most $2\theta_j$, and conditional on the first flips each pattern has probability at least $\theta_{j+1}^p$.
The first selected extension reaches $\beta_{j+1}m$, so applying \eqref{eq:lift} at level $j+1$ gives a descendant reaching $\beta_{j+2}m$.
By uniqueness it is the selected two-vertex extension.
This works in both orders.
Fix $a\in P$, use it on $S$, and use its selected one-vertex extensions outside $S$.
Every edge is properly colored by the choice on $S$ or by an agreeing extension to its endpoints.
\end{proof}

\section{The reduction}\label{sec:reduction}

We start with \textsc{3-Sat}~\cite{karp}.
For completeness, to obtain the graph $F$ take a triangle with vertices named true, false, and base.
Represent each variable by two adjacent literal vertices both adjacent to base.
For three Boolean inputs we can require that they are not all equal by adding a fresh triangle with its vertices adjacent to the three inputs, respectively.
If the inputs agree, only two colors are available.
Otherwise assign true and false to vertices opposite inputs of the other color and base to the remaining vertex.

Repeat literals to fill short clauses.
For a clause with inputs $a,b,c$, add a fresh variable $z$ and impose the two requirements on $(a,b,z)$ and $(\neg z,c,\mathrm{false})$.
If $a,b$ are false then $z$ and $c$ must be true.
Otherwise $z$ can be false.
Join the graph to a clique of size $r-3$.
The resulting graph $F$ is $r$-colorable exactly when the formula is satisfiable, with a coloring computable from a satisfying assignment.
An empty clause can be handled by taking $F=K_{r+1}$.

\subsection{Sites and comparisons}

Use the constants of \cref{lem:extend}, and let $d=b+1$.
For positive integers $h,u,v$ specified below, let $M=32dh$, $m=uM$, and $L=vm$.
At the root site of each set $S$ of at most $r$ vertices, take all assignments to the following strings.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
String & Length & Where it occurs\\
\midrule
$X_a$ & $m$ & One per label $a\in\col_S$\\
$Y$ & $L$ & At every set\\
$R_a$ & $M$ & One per label at nonempty sets\\
$Q$ & $dh$ & One at each nonempty set\\
\bottomrule
\end{tabular}
\end{center}
The tuple of all $R_a$ and $Q$ is the local datum $Z_S$, empty for $S=\emptyset$.
Write $T$ for the single $X$ string at $\emptyset$.
At each root provide the masks of \eqref{eq:mask} separately on the array $X$, on $Y$, and on $Z_S$ when present.
Give all local attachments together one incident link to an identity tree.
Use \cref{lem:direction} with precision $\varepsilon=\tau$ and bias bound $\rho$ to install
\[
 T\to Y\quad\text{at }\emptyset,\qquad
 Y\to Q\quad\text{and}\quad R_a\to X_a\ \ (a\in\col_S)
 \quad\text{at }S\ne\emptyset .
\]

At each nonempty set divide every $R_a$ into $32d$ consecutive windows of length $h$.
For every $d$-element subset of labels and every choice of one window per label in this subset, let $V$ be their concatenation in a fixed label order.
For each such choice attach a separate cycle applying $V\gets V\oplus Q$ and keeping all other bits fixed.
Its $h$ matchings add one position of all $d$ windows in parallel, using the corresponding bits of $Q$.
The number of these attachments is bounded in terms of $w,g$.

For each $S\subsetneq S'$ with $S=\emptyset$ or $|S'\setminus S|\le 2$, make one comparison by a partial matching
\begin{equation}\label{eq:copy}
 (x,y,0)\ \longmapsto\ (\Delta_{S'S}x,y,0).
\end{equation}
Surjectivity of restriction makes the map injective.
We route these comparisons as follows.
Give each root a distinct $t$-bit name, where $t$ is the larger of $p$ and the number of bits needed to name the roots.
From each root grow a binary tree of identity links of depth $t$.
Retain just the branches used below.
If the two roots have names $a$ and $c$, use the leaf addressed by $\rev(c)$ at $a$ and the leaf addressed by $\rev(a)$ at $c$, where $\rev$ reverses a bit string.
A leaf is used at most once.
Join them by a path with $2t+1$ internal sites.
Starting at the smaller set, use identity links on its product until the last link, which is \eqref{eq:copy}.
A root-to-root trip takes $4t+2$ links.
The auxiliary multigraph has maximum degree three.

\paragraph{Lengths and construction time.}
Here and below constants may depend on $w,g$.
Fix $u,v$ large enough that
$4A(p+1)M\le\tau m/4$ and $2Apm+\tau m\le L/32$.
Thus all ratios for \cref{lem:direction} are fixed.
For $n=|V(F)|$, we have $t=O(\log n)$.
Take $h$ a sufficiently large constant times $\log n$, rounded up to a sufficiently large fixed multiple as required by \cref{lem:direction}.
The overhead $A(4t+2)+O(\log m)$ for one comparison and a bounded number of mask addresses can be made at most $3\tau m/4$.

There are polynomially many sets and comparisons since $r$ is fixed.
Every product, mask tree, and attachment takes $2^{O(m)}=n^{O(1)}$ time to construct, including all matched pairs.
The actual graph has only a constant factor more vertices and edges than these explicit lists.
It is connected.
At each root we can toggle every bit.
All local copies connect back to their root by full matchings, each comparison is nonempty, and every other root is compared with $\emptyset$.

\subsection{From a coloring to a sequence}\label{sec:yes}

Fix a proper $r$-coloring of $F$.
Call its restriction at each set the \emph{selected label}.
In particular $T$ is selected.
Use the following erasures at the roots, in their local attachments, and in their binary trees.
Always erase a string in its fixed bit order.
\begin{enumerate}
\item Erase all unselected $X_a$, one bit position at a time across all roots.
At each position use $p$ time slots, assigning a different slot to each unselected label at a given root.
\item Erase the unselected $R_a$, then all $Q$.
\item Erase $Y$ in synchrony everywhere.
\item Erase the selected $X_a$, including $T$, in synchrony.
Finally erase the remaining $R_a$.
\end{enumerate}
Erasures without a synchronization requirement may be taken one bit at one root at a time.

All local steps are legal.
Each arrow forgets its target before its controlling string.
On a cycle adding $Q$ to $V$, while $Q$ is visible the matching acts bijectively on visible classes.
Once a bit of $Q$ is hidden, at most one of the $d$ windows remains visible, so a link can change at most one visible bit.
Fixed masks always permute visible classes.

\paragraph{Synchronizing copies.}
Consider a comparison from $S$ to $S'$.
On the matched pairs a bit of $X_a$ disappears at the larger end exactly when the last copy in a label extending $a$ disappears.
For unselected $a$ all these copies are unselected.
Assign $a$ the last of their slots at the smaller end of the final matching.
These slots are distinct, since different labels have disjoint sets of extensions.
The selected label retains a selected copy until the fourth step.
The local data in \eqref{eq:copy} are constant, so their erasures do not affect the comparison.

The internal sites follow the smaller root except for the slot assignment, which we change along the path of identities.
Fill the unused slots at both ends with distinct dummy names to obtain two permutations of the same $p$ names.
At most $p$ transpositions suffice to pass from the first to the second, by placing the names one at a time.
Use one transposition per identity link and repeat the last permutation if needed.
Use this schedule at every bit position.
Two consecutive permutations have at most one name exclusive to each of their prefixes of any common length.
Thus at all times the visible bits differ by at most one position on each side of an identity link.
This proves legality also during the first step.

\paragraph{Merging the remaining parts.}
Apply \cref{lem:binary} and remove the local attachments.
The remaining support graph is the binary forest with the paths between its leaves.
We give the binary merges in reverse as splits.
This is a version of the long-subdivision argument of Berg\'e, Bonnet, and D\'epr\'es~\cite[Theorem~2]{bbd} with a prescribed forest at the ends.

Let $l=2t$ and number the internal layers of the comparison paths $0,\ldots,l$ in order from smaller to larger set.
A forest vertex has the name of its root followed by its path bits.
The two leaf names of a comparison are reversals of one another.
First separate the forest depths from the root down, then the path layers in increasing order.
Throughout, each group meets at most three others, since only the leaf level meets both ends of the paths.

For $s=0,\ldots,l$, group the vertices at forest depth $j$ by the first $\min(t+j,s)$ bits of their names.
In path layer $i$ group by the two leaf prefixes of lengths $\max(0,s-i)$ and $\max(0,s-l+i)$, respectively.
At $s=0$ these are the groups just obtained.
At $s=l$ the two prefixes specify complementary pieces of the same name read from opposite ends.
They determine the path, so all groups are singletons.

To increase $s$ by one, refine forest levels from leaves to roots, then first prefixes from layer $l$ down to $0$, then second prefixes from $0$ up to $l$.
In each pass a group gains at most one bit and thus splits in two at most.
A child's prefix length equals its parent's or exceeds it by one, even across the moving boundary.
A forest group sees at most one parent group and at most two child groups.
From layer $i$ to $i+1$, the first length drops by zero or one and the second rises by zero or one.
At a moving boundary the updated length agrees with the old one across that boundary.
Thus a group meets at most two groups in each neighboring layer.
At an end layer the far prefix is empty, and the near prefix equals the leaf prefix or is one bit shorter.
An end group meets at most two leaf groups, and a leaf group meets at most one group at each end and one parent.

There are no edges within a level being refined.
During individual splits its fragments see subsets of the old neighbors, and outside groups see at most as many fragments as at the end of the refinement.
The support degree is therefore at most four throughout.
Reversing these splits finishes a binary sequence down to one part.
All schedules, component groupings, and splits can be computed by polynomially many scans of the explicit graph.

\subsection{From a sequence to a coloring}\label{sec:no}

Suppose that $G$ has a sequence of width at most $w$.
At the empty set take $T,Y$ independent and uniform.
Read the first partition with $H(J_\emptyset\mid T)\le L/32$.
This entropy starts at $L$, ends at zero, and decreases by at most one per merge since each new part has at most two old names.
Thus it is greater than $L/32-1$ at the chosen partition.
Use this single partition for all remaining arguments in the reduction.

The arrow $T\to Y$ gives $H(J_\emptyset\mid Y)>m/8$, since otherwise
$H(J_\emptyset\mid T)<\tau L\le L/128$.
This proves the first condition of \cref{lem:extend}.
For the third, undo the specified mask at $S'$, set the local data there to zero, follow \eqref{eq:copy} backwards, and restore the specified data at $S$.
The two changes of local data cost at most $4A(p+1)M+O(\log m)$ since each block has at most $(p+1)M$ bits.
By \eqref{eq:mask} and the choice of lengths the total cost is at most $\tau m+2A\log\binom B{|R|}$.
This is precisely the required list bound.

\paragraph{The role of $Y$.}
Fix a nonempty $S$ and an arbitrary law $\mu$ from the second condition of \cref{lem:extend}.
In each use of \cref{lem:direction}, a column of $X$ is one independent group of at most $p$ bits.
All additional uniform bits can be separate groups.
Given the other strings, the bits of any $X_a$ are independent and have both probabilities at least $\rho$ by the minimum mass of a column pattern.

For fixed $x,z$ and $T=t_0$, we can go from $(t_0,Y)$ to $(x,Y,z)$ at $S$ by the comparison from $\emptyset$ followed by masks.
This costs at most $2Apm+\tau m\le L/32$ independently of $Y$.
Averaging over $t_0,x,z$ gives
\[
 H(J_S\mid X,Z_S)\le H(J_\emptyset\mid T)+L/32\le L/16.
\]
The arrow $Y\to Q$ now yields, for $R=(R_a)_{a\in\col_S}$,
\begin{equation}\label{eq:Q}
 H(J_S\mid X,Y,R)<dh/128 .
\end{equation}

\paragraph{Bounding the number of choices.}
For a set $D$ of bit positions in $R$ let
$f(D)=H(J_S\mid X,Y,Q,R_{-D})$, where $R_{-D}$ comprises all bits outside $D$.
Identify a string with its set of positions.
By $R_a\to X_a$, if $E_a(S,\mu)\ge\tau m$ then $f(R_a)>M/8$.
Suppose we have $d$ such labels.

Choose one window per label successively.
If $D$ is the union of the windows chosen so far then $f(D)\le |D|\le dh=M/32$.
By monotonicity, adding the next whole string $R_a$ increases $f$ by at least $3M/32$.
The sum of the gains from adding its windows individually is at least this increase.
Indeed, the increase is the mutual information with $R_a$ given all data outside $D\cup R_a$.
Apply \eqref{eq:ind} to its independent windows under that conditioning.
Hence some window increases $f$ by at least $3h/32$.
For the resulting concatenation $V$ we have $f(V)\ge 3dh/32$.

Let $Z$ now denote all data other than $V,Q$, and write $J=J_S(V,Q,Z)$.
Given $Z$, the strings $V,Q$ are independent and uniform.
Let $V'=V\oplus Q$ and $J'=J_S(V',Q,Z)$.
The two input triples have the same law, and $V,V'$ are independent given $Z$.
Consequently
\[
 I(J;J'\mid Z)\le I(V,J;V',J'\mid Z)
 \le H(J\mid V,Z)+H(J'\mid V',Z)<2dh/128
\]
by \eqref{eq:Q}.
Since $H(J'\mid Z)=H(J\mid Z)\ge f(V)$, it follows that $H(J'\mid J,Z)\ge 5dh/64$.
But the cycle for the chosen windows and the trip to it and back give
$H(J'\mid J,Z)\le A(h+O(1))$.
The windows were chosen from the fixed partition, independently of the sample.
As $d>128A$ and $h$ is sufficiently large, this is a contradiction.
We have proved the second condition also at $S$.
It holds trivially at $\emptyset$, so \cref{lem:extend} gives a proper coloring of $F$.

\section{Comparing the information in two strings}\label{sec:direction}

To prove \cref{lem:direction}, we resample $X$ inside Hamming balls.
When the color reveals much of $X$, this changes the color by a large amount in conditional entropy.
When the color reveals little of $U$, we simulate the change by short walks.

For random variables $F,G$ and conditioning data $Z$ write
$\dist(F,G\mid Z)=H(F\mid G,Z)+H(G\mid F,Z)$.
This quantity satisfies the triangle inequality by the entropy chain rule.
A walk of cost $a$ changes either argument by distance at most $2a$, one list bound per direction.
Throughout this section the letters used for strings and colors are local to the comparison.

\subsection{Resampling in Hamming balls}

Let $k$ be an integer, $K=2^k$ and $n=K-1$.
Split a string $X$ of $nN$ bits into $N$ consecutive blocks of $n$ bits.
In each block index the positions by the nonzero vectors of $\mathbb F_2^k$ in a fixed order.
For a block $x$ let $\sigma(x)$ be the sum of the indices of its one bits.
Write $e_i$ for the unit string at position $i$, and $e_0=0$.
For $v\in\mathbb F_2^k$, the radius-one balls with centers of syndrome $v$ partition the block space.
Indeed the unique center of $x$ is $x\oplus e_{\sigma(x)+v}$.
We call $\sigma(x)+v$ the \emph{offset} in this ball.
Use the same $v$ for all blocks.

\begin{lemma}\label{lem:ball}
Fix $0<\rho\le 1/2$ and $0<\delta\le 1$.
Suppose the bits of $X$ are independent given finite data $Z$, with both bit probabilities at least $\rho$.
Let $F=f(X,Z)$ have $H(F\mid Z)\ge\delta nN$.
For a constant $\alpha>0$ depending only on $\rho,\delta$, all sufficiently large $k$, and every $N\ge1$, there is a $v$ for which replacing the offsets by independent uniform offsets to obtain $X'$ gives
$\dist(F,f(X',Z)\mid Z)\ge\alpha kN$.
\end{lemma}

\begin{proof}
First take $V$ uniform on $\mathbb F_2^k$ independently of $X,Z$.
Given $V,Z$ and the centers of $X$, sample $Y$ independently from the conditional law of $X$.
Let $R_j,T_j$ be the offsets of $X,Y$ in block $j$, respectively, and let $R,T$ be their vectors.
Conditional on $Z,V$, the block pairs are independent, and each endpoint has the original law of $X$ given $Z$.
Given a center and $Z,V$, each offset has probability between $\rho^2/K$ and $\rho^{-2}/K$, since two words in the ball differ in at most two bits.
Let $G=f(Y,Z)$ and $Q=H(G\mid F,Z,V)$.

\paragraph{Predicting the next bit.}
Order all positions from left to right.
For a position $i$ let $X_{<i}$ be its preceding bits and let
$a_i=\Pr(X_i=1\mid Z)$ and $p_i(X)=\Pr(X_i=1\mid F,Z,X_{<i})$, evaluated at the sample.
Use the same prediction rule on $G,Z,Y_{<i}$ for $p_i(Y)$, choosing arbitrary values on null inputs.
The advantage in mean prediction between the two values of the bit is
\[
 b_i=\E[p_i(X)\mid X_i=1,Z]-\E[p_i(X)\mid X_i=0,Z]
     =\frac{\Var(p_i(X)\mid Z)}{a_i(1-a_i)}.
\]
Indeed $\E[X_i p_i(X)\mid Z]=\E[p_i(X)^2\mid Z]$.
For Bernoulli parameters $x,a$, the divergence from $x$ to $a$ is at most $(x-a)^2/(a(1-a)\ln 2)$ by $\ln z\le z-1$.
Expand $H(F\mid Z)=I(F;X\mid Z)$ in position order.
The prior prediction at position $i$ is $a_i$ by independence.
Applying the divergence bound to the posterior gives
$\sum_i\E b_i\ge(\ln 2)\delta nN\ge\delta nN/2$.

\paragraph{A discrepancy at the new offset.}
Write $\Delta_i=|p_i(X)-p_i(Y)|$.
In expressions involving $T_j$ identify each nonzero block index with its position in block $j$.
For any such position $i$ we claim
\begin{equation}\label{eq:offset}
 \E[\mathbf 1_{\{T_j=i\}}\Delta_i\mid Z]\ge
 \frac{\rho^2(n-1)}{K^2}\left(b_i-\frac{1}{\rho\sqrt{n-1}}\right).
\end{equation}
Fix $Z$ and the original block $x$.
For each nonzero $u\ne i$, the event $R_j=u$ has probability $1/K$ by the uniform choice of $V$.
Then $T_j=i$ has probability at least $\rho^2/K$.
Keep probability mass exactly $\rho^2/K^2$ of this joint event for each $x,u$, discarding a suitable fraction independently of the other blocks.
On this mass the original block retains its product law, $u$ is uniform among the $n-1$ other positions, and the new block is $x\oplus e_i\oplus e_u$.
Each endpoint separately retains its product law on the other blocks, even for the value of $V$ determined by $x,u$.

Flipping a uniformly random one of the $n-1$ other bits changes their product law by total variation at most $1/(\rho\sqrt{n-1})$.
The density relative to the original law is the average of $n-1$ independent ratios, each the probability of the opposite bit divided by that of the observed bit.
These ratios have mean one and are bounded by $1/\rho$.
The claimed bound follows by the variance of the average.
Thus conditional on $X_i=s$ on the retained mass, the mean prediction on $Y$ differs by at most this bound from the original mean prediction given $X_i=1-s$.
The expectation of the absolute difference dominates the absolute difference of the means, proving \eqref{eq:offset}.

For large $k$ the error in parentheses is at most $\delta/4$.
Since $n(n-1)/K^2\ge1/4$ for $n\ge3$, summing gives
\begin{equation}\label{eq:hits}
 \E\sum_{j:T_j\ne0}\Delta_{T_j}\ge\lambda N,
 \qquad \lambda=\rho^2\delta/16 .
\end{equation}

\paragraph{Few large discrepancies.}
We may assume $Q\le kN$.
Give each predictor the additional data needed to know $F,G,Z,V,R,T$.
The two enhanced predictors then have equivalent conditioning, since the offsets convert either prefix to the other.
Their predictions agree off the at most $2N$ flipped positions, whose locations are known.
On the $X$ side the chain rule bounds the sum of expected divergences of the enhanced predictions from the old ones by $I(X;G,V,R,T\mid F,Z)\le Q+k+2kN$.
The same holds on the $Y$ side by exchangeability.
Bernoulli divergence is at least twice the squared difference of the parameters, since its second derivative in the first parameter is at least four and it is minimized at equality.
Bounding the square of a sum of three differences by three times the sum of their squares gives
$\E\sum_i\Delta_i^2\le3(Q+k+2kN+2N)\le20kN$.

\paragraph{Recovering offsets in order.}
Call a discrepancy large if it is at least $\lambda/2$.
By \eqref{eq:hits} the expected number of nonzero $T_j$ with a large discrepancy is at least $\lambda N/2$.
The expected total number of large discrepancies is at most $80kN/\lambda^2$.

Given $X,Z,V,G$ and the true offsets $T_1,\ldots,T_{j-1}$, the decoder knows the earlier blocks of $Y$.
In block $j$ it scans the positions assuming the block equals its center.
It lists the first $k^2$ positions with a large discrepancy under this assumption.
If $T_j\ne0$, the decoder computes the true prediction probabilities up to and including position $T_j$, since they use only preceding bits.
Thus a large discrepancy at $T_j$ places it on this list unless the block contains more than $k^2$ large discrepancies.
Such blocks number at most $80N/(\lambda^2 k)$ in expectation.
For large $k$ the expected number of hits is at least $\lambda N/4$.

Given $X,Z,V$, the offsets $T_j$ are independent with maximum mass $\rho^{-2}/K$.
After seeing $G$, describe each offset in order with a hit bit and either a list index or the full offset.
The chain rule therefore gives
\begin{align*}
 Q&\ge I(T;G\mid X,Z,V)\\
  &\ge N(k-\log(\rho^{-2}))-N(1+k)+(\lambda N/4)(k-2\log k)
   \ge \alpha kN
\end{align*}
for $\alpha=\lambda/8$ and sufficiently large $k$.
The first inequality uses that $X,Z$ determine $F$.

Finally, use the same independent uniform offsets to define $X'$ from the common centers of $X$ and $Y$.
For $F'=f(X',Z)$ the pairs $(F,F')$ and $(G,F')$ have the same conditional law given $Z,V$.
Hence $Q\le H(F'\mid F,Z,V)+H(G\mid F',Z,V)=\dist(F,F'\mid Z,V)$.
Averaging over $V$ proves the lemma.
\end{proof}

\subsection{A deterministic family of permutations}\label{sec:tables}

For distributions on a finite set let $\TV$ denote total variation, equivalently half the sum of absolute differences of masses or the largest probability difference over events.

\begin{lemma}\label{lem:permutations}
Fix $K$ and rational $\xi>0$.
Let $P$ be a positive integer with $PK\ge128\ell/\xi^2$ and $P=O(\ell)$.
For all sufficiently large $\ell$ one can construct, in deterministic time $2^{O(\ell)}$, permutations $\pi_{u,t}$ of $[K]$ for $u\in\{0,1\}^\ell$ and $t\in[P]$ with the following guarantee.
If $U$ has maximum mass at most $2^{-\ell/4}$ and $T,F,G$ are independent uniforms on $[P],[K],[K]$, independent also of $U$, then
\[
 \TV\big((T,F,\pi_{U,T}(F)),(T,F,G)\big)\le\xi .
\]
\end{lemma}

\begin{proof}
A row is a tuple of $P$ permutations, one per index $t$.
For an event $E\subseteq[P]\times[K]\times[K]$ count the hits $(t,f,\pi_t(f))\in E$ of a row.
For independent uniform permutations the mean count is $|E|/K$.
Call a row bad for $E$ if it exceeds this mean by more than $\xi PK/2$.

Expose the $PK$ images successively and follow the conditional expectation of the count.
Two choices for the next image can be coupled by interchanging two images, changing at most two hits.
Hence each increment has conditional mean zero and belongs to $[-2,2]$.
By convexity its conditional exponential moment at $z>0$ is at most $\cosh(2z)\le\exp(2z^2)$, the last inequality following from the power series.
Successive conditioning and Markov's inequality at $z=\xi/8$ bound the probability of a bad row by
$\exp(-\xi^2 PK/32)\le2^{-4\ell}$.

Choose rows one by one to minimize $\sum_E 2^{\ell n_E}$, where $n_E$ counts bad rows so far for $E$.
A random next row multiplies the expectation of each term by at most $1+2^{-3\ell}$, so the greedy choice gives a final sum at most
$2^{PK^2}(1+2^{-3\ell})^{2^\ell}\le 2^{PK^2+1}$.
Thus $n_E\le(PK^2+1)/\ell$.
There are $2^{PK^2}$ events and $(K!)^P$ possible next rows.
Both are $2^{O(\ell)}$, and the integers in the minimization have $O(\ell)$ bits, even for a candidate extra row.
This gives the stated construction time.
For any event, its probability excess over the uniform triple is at most
$\xi/2+((PK^2+1)/\ell)2^{-\ell/4}\le\xi$.
\end{proof}

We will use an index $t=(i,s)$ uniform on $[N]\times[S]$.
The input symbol $F$ may have a law depending on $i$, of maximum mass at most $\kappa/K$, independently of $s,U,G$ given $i$.
In this case the bound becomes $\kappa\xi$.
Indeed, each mass in the two distributions is reweighted by the same factor of at most $\kappa$.

\subsection{The attachment}

We prove \cref{lem:direction} using the permutations of \cref{sec:tables}.
Let $\ell=|U|$.
Partition $X$ into consecutive windows of length $\ell/k^2$, where $k$ will be a sufficiently large fixed integer.
For a fixed rational length ratio we may take $k$ a multiple of its denominator so the number of windows is integral.
Take $\ell$ divisible by $k^2(K-1)$ for $K=2^k$.
It suffices to prove the implication for each window with all other bits of $X$ included in $Z$.
The premise is unchanged, the distributional assumptions persist, and \eqref{eq:ind} sums the conclusions.
Use a separate branch for each window.

For the rest of the proof $X$ denotes one window, split into $N$ blocks of length $K-1$, so $\ell=k^2(K-1)N$.
Use $\alpha$ from \cref{lem:ball} with $\delta=\varepsilon$.
Let $B=20A$, $\kappa=\rho^{-2}$, $\eta=\alpha/(1000B)$ and $\xi=\eta/\kappa$.
Take $S=2^c$ the least power of two at least $128 k^2/\xi^2$, so $c=O(\log k)$.
Use \cref{lem:permutations} with $P=NS$, identifying the $K$ symbols with the possible offsets, and write $\pi_{u,i,s}$ for its permutations.
Here $PK\ge128\ell/\xi^2$ and $P=O(\ell)$.

\Cref{fig:attachment} shows the branch for one window.
It starts at a copy called site $0$, at distance $a$ identity links from the original site.
For fixed $k$, $a$ is bounded independently of $N$.
From site $0$ run a path of $N$ identity links to sites $1,\ldots,N$.
At site $i\ge1$ attach by one link a binary tree of depth at most $k$ with loops for toggling the individual bits of block $i$.
Changing between any two offsets of the same ball there takes at most two toggles with their trips, hence at most $4k+6$ links.
The cost is at most $Bk$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,every node/.style={font=\small}]
\draw[dashed] (-1.7,0)--(0,0);
\node[anchor=east] at (-1.7,0) {original site};
\draw (0,0)--(1.9,0)--(4,0) (6.4,0)--(7.4,0);
\draw[dotted] (4,0)--(6.4,0);
\foreach \x/\t in {0/0,1.9/1,4/2,7.4/N}{
 \fill (\x,0) circle (1.7pt);
 \node[above] at (\x,0) {$\t$};}
\foreach \x/\t in {1.9/1,4/2,7.4/N}{
 \draw (\x,0)--(\x,-.45);
 \draw[fill=ink!6] (\x,-.45)--(\x-.58,-1.15)--(\x+.58,-1.15)--cycle;
 \node[below] at (\x,-1.18) {block $\t$};}
\draw (0,0)--(0,-.45);
\draw[fill=ink!6] (0,-.45)--(-1.2,-1.15)--(1.2,-1.15)--cycle;
\foreach \x in {-.95,-.62,.62,.95} {\draw (\x,-1.3) circle (.15);}
\node at (0,-1.27) {$\cdots$};
\node[below] at (0,-1.55) {one cycle per $(v,s_1,\ldots,s_N)$};
\end{tikzpicture}
\caption{The attachment for one window. Triangles represent trees of identity links. The tree at site $i\ge1$ has a loop for each bit of block $i$.}
\label{fig:attachment}
\end{figure}

The other branch from site $0$ leads by one identity link to a binary tree of depth $k+cN$.
For each $v\in\mathbb F_2^k$ and $(s_1,\ldots,s_N)\in[S]^N$ there is one leaf.
A cycle at the leaf applies $\pi_{U,i,s_i}$ to the offset of block $i$ in the balls for $v$, simultaneously for all $i$.
It preserves the centers, $U$, and $Z$.
The indices $s_i$ are specified by the route to the leaf.

Each permutation is a product of at most $K$ transpositions, each realizable by at most three swaps between zero and a nonzero offset.
Make $3K$ passes through the $K-1$ nonzero offsets.
In each block perform at most one prescribed swap per pass at the appropriate position, using identities elsewhere.
For each value of $U$ these choices are fixed.
A swap of zero with $j$ changes only physical bit $j$ in that block.
Each step is a bijection, and the full trip from site $0$ costs $AL_0$, where $L_0=2(1+k+cN)+3K(K-1)$.
All trees and matching lists take $2^{O(m)}$ time to construct, since $k$ is fixed.

To see legality, while any bit of $X$ is visible all bits of $U$ are visible.
In a fully visible block each matching acts by a known bijection.
A fully erased block has no effect on the other blocks.
In the one possible partially visible block a matching changes at most one bit.
Once $X$ is gone, every matching on a permutation cycle fixes the visible data.
This proves the first property of \cref{lem:direction}.

\subsection{How much can the colors reveal about the control?}

Fix a partition of red degree at most $w$.
Let $J$ denote the original site's color, and $J_i$ the color at site $i$ for $0\le i\le N$.
Assume $H(J\mid X,Z)\le\ell/8$.
For fixed $x,z$, let $p_{x,z}(j)=\Pr_U[J(U,x,z)=j]$.
We first show
\begin{equation}\label{eq:heavy}
 \Pr\big[p_{X,Z}(J(U,X,Z))<2^{-\ell/4}\big]=o(1)
\end{equation}
as $N$ tends to infinity at fixed $k$.

Let $D=-\log p_{X,Z}(J(U,X,Z))$.
Its mean is at most $\ell/8$.
Resample one independent column of $(X,Z)$, fixing all other columns.
For any old and new column values, each old color has at most $L=\ell^{O(1)}$ possible new colors and conversely, by the single-bit walks.
For an old color of mass $p$, the mass going to colors of mass below $p2^{-s}$ is at most $Lp2^{-s}$.
Summing and reversing gives $\Pr[|\Delta D|>s]\le 2L2^{-s}$.
This comparison uses the same uniform $U$ at both ends.
For resampling a control bit, independently toggle it with probability $1/2$ and use the same argument, since the toggle preserves the uniform law.

Integrating the tail, using the trivial bound one up to $\log(2L)$, gives $\E(\Delta D)^2=O(\log^2\ell)$.
Reveal the independent columns and control bits in order.
Successive differences of the conditional means of $D$ are orthogonal, and each difference is the conditional expectation of the change on resampling the newly revealed coordinate.
By Jensen's inequality $\Var D=O(\ell\log^2\ell)$, since there are $O(\ell)$ coordinates.
Chebyshev's inequality proves \eqref{eq:heavy} uniformly over the allowed laws and partitions.

\paragraph{Two tables per block.}
Fix any $v$.
Let $C$ and $F$ be the vectors of centers and offsets of $X$.
Choose independent uniform indices $s_i\in[S]$ and independent uniform offsets $G_i$, independent of the input.
Let $X^i$ have centers $C$, offsets $G_j$ for $j\le i$, and offsets $\pi_{U,j,s_j}(F_j)$ for $j>i$.
Thus $X^0$ is the result of one trip around the chosen cycle and $X^N=X'$ is the uniform resampling.
In expressions for colors suppress the arguments $U,Z$.
For $i\in[N]$ form two tables.
Let $A_i(f)$ and $D_i(f)$ be the colors at site $i$ for $X$ and $X^{i-1}$, respectively, with the offset of block $i$ set to $f$.
In particular $D_i(G_i)=J_i(X^i)$.
Neither table at $i$ uses $F_i,s_i,G_i$.
Tables at other positions can use these variables.

Let $W=(Z,C,F,(s_i)_i,(G_i)_i)$.
For fixed $W$ let $\mathcal T$ be the tuple of all the tables, a function of $U$.
We claim that except with probability $o(1)$ over $W,U$ the conditional law of $U$ given $W,\mathcal T$ has maximum mass at most $2^{-\ell/4}$.
Indeed, restrict first to controls with original color of mass at least $2^{-\ell/4}$.
There are at most $2^{\ell/4}$ such colors at fixed $W$.
From one such color, reaching site $0$ and following the cycle trip costs at most $A(a+L_0)$ to specify the two colors there.
At step $i$, move the original and current modified colors one link to site $i$, at cost $2A$.
All $K$ entries of each table are on lists of size at most $2^{Bk}$ from these two colors by the bit toggles at site $i$.
The tables specify both $J_i(X)$ and $D_i(G_i)$ for continuing the walk.
Thus the number of possible table tuples for the restricted controls is at most
\[
 2^{\ell/4+A(a+L_0)+N(2A+2KBk)}\le 2^{\ell/2}.
\]
Here $\ell=k^2(K-1)N$ and $c=O(\log k)$, so we can first choose $k$ sufficiently large and then $N$ sufficiently large.
The law of $U$ given $W$ is uniform.
Tuples just counted whose \emph{full} preimage has size less than $2^{\ell/4}$ therefore have total mass at most $2^{-\ell/4}$.
Together with \eqref{eq:heavy} this proves the claim.

\subsection{Replacing the offsets one at a time}

Let $I$ be uniform on $[N]$, independently of everything so far.
Consider the two tuples
\begin{align*}
 &(I,Z,A_I(F_I),D_I(0),D_I(\pi_{U,I,s_I}(F_I))),\\
 &(I,Z,A_I(F_I),D_I(0),D_I(G_I)).
\end{align*}
Their total variation is at most $2\eta$ for sufficiently large $N$.
To prove this, first draw fresh values of $F_I,s_I,G_I$ from their joint conditional law given $I,C,Z$.
Use them only in evaluating the displayed entries, leaving $W$ and the tables unchanged.
This preserves the two displayed laws.
Indeed, given $I=i,C,Z$ the original offsets are independent across blocks, and the pair of tables at $i$ ignores the three inputs we redraw.

Now condition on $W,\mathcal T$.
The index $I$ is still uniform.
The fresh inputs, given $I$, are independent of the remaining control, and the fresh $F_I$ has maximum mass at most $\kappa/K$ by the two-bit probability ratio within a ball.
Apply \cref{lem:permutations} with the reweighting following its proof.
On the large preimages, replacing the output of the permutation by the fresh $G_I$ costs at most $\kappa\xi=\eta$ in total variation, even retaining $I,s_I,F_I$ with their fresh values.
Reading the now fixed tables cannot increase total variation, since any event pulls back to an event.
Averaging and paying $o(1)$ for small preimages proves the bound.
Redrawing before conditioning is what permits us to use the whole collection $\mathcal T$.

The first four entries of the two displayed tuples have identical laws.
Couple them identically, and given them match as much mass as possible on the last entry.
This leaves disagreement probability at most $2\eta$, since the sum of the unmatched masses averaged over the common entries is the total variation.
Given either last color, the lists through the shared color $D_I(0)$ leave at most $2^{2Bk}$ possibilities for the other.
An indicator of disagreement and, in case of disagreement, a list index give conditional entropy at most $1+4\eta Bk$ in each direction.
By the triangle inequality for $\dist$ conditional on $I,Z$,
\begin{align*}
 \frac{1}{N}\sum_{i=1}^N\big(&\dist(J_i(X),J_i(X^i)\mid Z)\\
 &-\dist(J_i(X),J_i(X^{i-1})\mid Z)\big)\le 2+8\eta Bk .
\end{align*}
Here conditioning on $I$ takes the average of the individual differences.

At site $0$ the distance from the original to the transformed color is at most $2AL_0$.
Moving to the next site costs at most $2A$ per color in distance, hence $4A$ for the pair.
Returning both from site $N$ to the original site costs at most $4A(N+a)$.
Summing gives
\begin{align*}
 \dist(J(U,X,Z),J(U,X',Z)\mid Z)
 &\le 2AL_0+4A(2N+a)+N(2+8\eta Bk)\\
 &<\alpha kN .
\end{align*}
Indeed, after division by $kN$ the terms proportional to $N$ contribute $8\eta B+(4Ac+8A+2)/k$, less than $\alpha/2$ for large $k$ since $c=O(\log k)$.
All remaining terms tend to zero as $N$ grows at fixed $k$.
All lower bounds on $k$ and then $N$ are effective and uniform in the coloring, distribution, and $v$.
Conditioning further on $U$ only decreases both terms of the distance.
If $H(J\mid U,Z)\ge\varepsilon |X|$, \cref{lem:ball} with external data $(U,Z)$ now gives a contradiction for some $v$.
This proves \cref{lem:direction}.

\mainresult*
\begin{proof}
Apply the construction of \cref{sec:reduction} using the attachment just proved.
\Cref{sec:matching,sec:reduction} give the graph restrictions and the deterministic polynomial running time.
A satisfying assignment gives the sequence of \cref{sec:yes}.
Conversely, by \cref{sec:no}, a sequence of width at most $w$ gives a proper $r$-coloring of $F$, which implies satisfiability.
\end{proof}

\end{document}